\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rt}{\tilde r}

\title{The Diagonal Online Ramsey Number of Paths:\\A Lower Bound with a Smaller Second-Order Term}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the online Ramsey game Builder reveals the edges of a graph on countably many vertices one at a time (each edge at most once), Painter colours each edge red or blue at once, and Builder wins when a monochromatic path $P_n$ on $n$ vertices appears. We show $\rt(P_n)\ge 5n/2-\sqrt{2n}-11/2$ for every $n\ge3$, which has the same leading term as the previous lower bound $5n/2-2\sqrt n-6$ and a smaller second-order term. More precisely, for $M=\lfloor n/2\rfloor$, $d\ge1$ and $n\ge2d+1$, $\rt(P_n)\ge2n-1+M-\max(2d+1+\lfloor M/(2d)\rfloor,\,4d)$. The Painter strategy is the one of the previous bound; the new part is a sharper weight argument, and we show that for this strategy the $\sqrt n$ term cannot be improved in the range $2d\le M-1$.
\end{abstract}

\section{Results}

Rounds are edges: Builder wins in the round in which a blue or red $P_n$ appears.

\paragraph{Previous best bounds.} $2n-3\le\rt(P_n)\le4n-7$ \cite{GKP08}, and $\rt(P_n)\ge5n/2-2\sqrt n-6$ \cite{S26}, which supports the leading constant $5/2$ predicted in \cite{CDLL15}. The bound here has the same leading term and a smaller second-order term ($\sqrt2\sqrt n$ instead of $2\sqrt n$). To our knowledge the bound is new.

\begin{theorem}\label{thm:1}
For $d\ge1$ and $n\ge2d+1$, with $M=\lfloor n/2\rfloor$: $\rt(P_n)\ge2n-1+M-\max(2d+1+\lfloor M/(2d)\rfloor,\,4d)$.
\end{theorem}

\begin{corollary}\label{cor}
$\rt(P_n)\ge5n/2-\sqrt{2n}-11/2$ for all $n\ge3$.
\end{corollary}

\begin{theorem}\label{thm:2}
Let Painter use Strategy 1 of \cite{S26} with depth $d$. If $n\ge6$ and $2d\le M-1$, Builder beats it in $2n-2-2d+M-\lfloor M/(2d)\rfloor$ rounds. If also $4d\le2d+1+\lfloor M/(2d)\rfloor$, this equals the bound of Theorem~\ref{thm:1}. If $2d-1>\lfloor M/(2d)\rfloor$, the bound of Theorem~\ref{thm:1} is smaller than this number of rounds (for $n=10$, $d=2$: $16$ against $18$), and the exact value of the strategy is not determined here. For every $d$ with $2d\le M-1$ the strategy guarantees at most $2n-1+M-2\sqrt M\le5n/2-\sqrt{2n-2}-1$.
\end{theorem}

\paragraph{Scope.} The upper bound $4n-7$ and the leading constant are not improved. For $n\le16$ the bound $2n-3$ is larger than the closed form $5n/2-\sqrt{2n}-11/2$, while the bound of Theorem~\ref{thm:1} with the best $d$ exceeds $2n-3$ from $n=6$ on. Several small values are known exactly from computations, see \cite{S26}; the point of the bound is large $n$. Theorem~\ref{thm:2} covers $2d\le M-1$ only; larger $d$ is not covered.

\section{Notation and structure facts}

Fix $d\ge1$. For a graph $G$, $e(G)$ is its number of edges and $G[S]$ the subgraph induced by $S$. Put $S_0(G)=V(G)$ and $S_{i+1}(G)=$ the vertices of $S_i(G)$ with degree at least $2$ in $G[S_i(G)]$. Let $A=S_d(G)$ and $s_d(G)=|A|$. The number $s_d$ is monotone under adding edges, and $s_d(P_n)=n-2d$ for $n\ge2d$.

\emph{Strategy 1 of \cite{S26} with depth $d$:} Painter colours an edge $e$ red iff $s_d(R+e)\le n-2d-1$, where $R$ is the red graph before the round; its vertices are all vertices touched so far, including those without a red edge. Then no red $P_n$ ever appears. The height of a rooted tree is the number of vertices on a longest root-to-leaf path. $D(T)$ is the number of vertices on a longest path of a tree $T$. A centre of a tree is a middle vertex of a longest path (two if $D(T)$ is even, one if it is odd).

\begin{itemize}
\item[(F1)] If $u,v\in A$, all vertices of any $u$-$v$ path lie in $A$ (induction over the rounds), and no vertex of a cycle is ever deleted. So $V\setminus A$ induces a forest, and each component of it has at most one edge to $A$. If it has exactly one, call it a \emph{hanging tree}, rooted at the endpoint outside $A$ of that edge.
\item[(F2)] A hanging tree has height at most $d$: a vertex of height $H$ with a further neighbour on the root side is deleted in round $H$ or later (induction on $H$), and everything outside $A$ is deleted by round $d$.
\item[(F3)] A component $T$ disjoint from $A$ (a \emph{small tree}) is a tree with $D(T)\le2d$, since $P_{2d+1}$ has a survivor.
\item[(F4)] A component $C$ that meets $A$ and is a tree has at least two hanging trees. Indeed $G[A\cap C]$ is a tree by (F1). If it has one vertex, this vertex has at least $2$ neighbours in $S_{d-1}$, all outside $A$. Otherwise take two leaves of $G[A\cap C]$; each has degree at least $2$ in $G[S_{d-1}]$ and only one neighbour in $A$, so each has a neighbour outside $A$. Different edges to $A$ give different hanging trees by (F1).
\item[(F5)] A rooted tree of height $H\le d$ attached by one edge at its root to anything is completely deleted within $H$ rounds.
\end{itemize}

\begin{lemma}[\cite{S26}, Lemma 1]\label{lem:A}
Adding one edge raises $s_d$ by at most $2d$.
\end{lemma}

\section{The weights}

\begin{lemma}\label{lem:B}
For every $G$ and $d\ge1$ there is $w:V\to\{0,\frac12,1\}$ with (i) $\sum w\le e(G)-s_d(G)$, and (ii) $w(x)+w(y)\ge1$ for every nonedge $xy$ with $s_d(G+xy)-s_d(G)\ge2$.
\end{lemma}
\begin{proof}
\emph{Definition.} $w=0$ on $A$ and $w=1$ outside $A$, except: a small tree $T$ with $D(T)=2d$: its two centres get $1/2$ each; a small tree $T$ with $D(T)\le2d-1$: one centre gets $0$ (rooted there, $T$ has height at most $d$); a component meeting $A$ that is a tree: the roots of two of its hanging trees (F4) get $1/2$ each.

\emph{(i).} Small tree: the total weight is at most $|T|-1=e(T)$. Tree component $C$ meeting $A$: $|C\setminus A|-1=e(C)-|C\cap A|$. Component $C$ meeting $A$ with a cycle: $|C\setminus A|\le e(C)-|C\cap A|$.

\emph{(ii).} Suppose $w(x)+w(y)<1$. Then one endpoint, say $x$, has $w(x)=0$ and $w(y)\in\{0,\frac12\}$. We claim that $S_d(G+xy)$ is contained in $A\cup\{y\}$ if $w(y)=\frac12$, and in $A$ if $w(y)=0$; so the increase is at most $1$. Hanging trees and small trees not containing $x$ or $y$ are deleted as before (F2, F5; each keeps at most its one edge to $A$). Rooted at an endpoint $z$ of weight $\frac12$, all subtrees below $z$ have height at most $d$: if $z$ is a centre of a small tree with $D=2d$, the branch towards the other centre has height $d$ and the others at most $d-1$; if $z$ is the root of a hanging tree, the branches have height at most $d-1$. So by (F5) everything below $z$ is deleted, whatever is attached at $z$. The same holds for a centre of weight $0$: its branches have height at most $d-1$. It remains to treat $x$ and $y$ themselves, up to exchanging $x$ and $y$.
\begin{itemize}
\item $x,y\in A$: both endpoints survive rounds $1,\dots,d$ already, so no survivor set changes.
\item $x\in A$, $y$ a zero-weight centre: the tree of $y$ has height at most $d$ and hangs on $x$ by one edge, so it is deleted by (F5).
\item $x\in A$, $w(y)=\frac12$: only $y$ can be new.
\item $x$ a zero-weight centre, $w(y)=\frac12$ (then $y$ lies in another component): the tree of $x$ has height at most $d$ and is deleted by (F5); only $y$ can be new.
\item $x,y$ both zero-weight centres (different trees): all branches are gone after $d-1$ rounds, so before round $d$ both $x$ and $y$ have degree at most $1$ and are deleted by round $d$.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[\cite{S26}, Lemma 2, integer form]\label{lem:C}
If a path $Q$ on $n$ vertices has all its edges among the nonedges $e$ with $s_d(G+e)>s_d(G)$, then $e(G)\ge s_d(G)+M-\lfloor M/(2d)\rfloor$.
\end{lemma}
\begin{proof}
\cite{S26} gives a vertex cover $W$ of these nonedges with $e(G)-s_d(G)\ge(1-\frac1{2d})|W|$. Here $|W|\ge\tau(P_n)=M$, where $\tau$ is the minimum size of a vertex cover; the left side is an integer, and $\lceil M-M/(2d)\rceil=M-\lfloor M/(2d)\rfloor$.
\end{proof}

\section{Proofs}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Let Builder win in round $N$ with the path $Q=P_n$; $Q$ is blue, since no red $P_n$ appears. Let $R$ be the final red graph and $a=s_d(R)\le n-2d-1$. For an edge $e$ of $Q$, let $R_t$ be the red graph just before the round in which $e$ was drawn; then $s_d(R_t+e)\ge n-2d$, so by monotonicity $s_d(R+e)\ge n-2d$. Hence every edge of $Q$ raises $s_d(R)$ by at least $j:=n-2d-a\ge1$.
\begin{itemize}
\item Case $j=1$: $a=n-2d-1$, and Lemma~\ref{lem:C} gives $e(R)\ge n-2d-1+M-\lfloor M/(2d)\rfloor$.
\item Case $j\ge2$: by Lemma~\ref{lem:A}, $a\ge n-4d$. $Q$ contains a matching of $M$ edges, each with $w$-sum at least $1$ by Lemma~\ref{lem:B}(ii), so $e(R)-a\ge\sum w\ge M$ and $e(R)\ge n-4d+M$.
\end{itemize}
Add the at least $n-1$ blue edges.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
Take $d=\lceil\sqrt M/2\rceil$. It satisfies $n\ge2d+1$ ($n\ge3$) and $\sqrt M\le2d<\sqrt M+2$. Both terms of the maximum are at most $2\sqrt M+4$, so $\rt(P_n)\ge2n-5+M-2\sqrt M$. For even $n$ this is $5n/2-5-\sqrt{2n}$, for odd $n$ it is $5n/2-11/2-\sqrt{2n-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
Put $m=n-2d-1\ge\lceil n/2\rceil\ge3$ and write $M=2dq+r$ with $0\le r<2d$, $q\ge1$. Builder draws: (1) a cycle $C_m$; (2) $q$ disjoint paths $P_{2d}$; if $r>0$ and $d\ge2$, add $r$ leaves at the second vertex of one of them (the longest path stays $2d$); if $d=1$ and $r=1$, draw one more $K_2$ and use one of its vertices.

The final red graph has $s_d=m=n-2d-1$, so by monotonicity all these edges are red; their number is $m+M-q$ in all cases. Let $U$ be the $M$ chosen tree vertices. Rooted at any $y\in U$, the tree has height at least $d+1$ (its radius), so $y$ joined to a cycle vertex has a surviving neighbour on the cycle and a branch of height at least $d$, and survives $d$ rounds. So each edge between the cycle and $U$ is blue. As the cycle has at least $\lceil n/2\rceil$ vertices, Builder draws a blue $P_n$ alternating between the cycle and $U$, with $n-1$ edges. The total is $(n-1)+(n-2d-1)+M-q$ with $q=\lfloor M/(2d)\rfloor$. Since $2d+\lfloor M/(2d)\rfloor>2d+M/(2d)-1\ge2\sqrt M-1$, this is less than $2n-1+M-2\sqrt M$.
\end{proof}

\section{Small $n$ and checks}

Theorem~\ref{thm:1} with $d=1$ gives $\rt(P_n)\ge5,7,10,12,14,16,19,21$ for $n=4,\dots,11$. The value $\lceil5(n-1)/2\rceil-3$ predicted in \cite{CDLL15} is $7,10,12,15,17,20,22$ for $n=5,\dots,11$, so the bound equals it for $n=5,6,7$ and is one below it for $n=8,\dots,11$.

The exact checks (Lemma~\ref{lem:B} on all graphs with at most $7$ vertices for $d=1,2,3$ and on random graphs with $8$ to $22$ vertices; the Builder construction of Theorem~\ref{thm:2} for all pairs $(n,d)$ with $5\le n\le60$ and $2d\le M-1$; exhaustive Builder play against the strategy for $n=4,5$) take about $35$ seconds and are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-ramsey-paths-diagonal}.

The author chose the problems and is responsible for the content.

\end{document}